\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[hmargin=29mm,vmargin=27mm]{geometry}
\usepackage{amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Exact growth of Brauer invariants of a fixed K3 surface},
 pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\gLie}{\mathfrak g}
\newcommand{\LL}{\mathcal L}
\newcommand{\U}{\mathrm U}
\newcommand{\Hdg}{\mathrm{Hdg}}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\disc}{disc}
\title[Exact growth of Brauer invariants of a K3 surface]{Exact growth of Brauer invariants\\ of a fixed K3 surface}
\author{Roy van Rijn}
\date{}

\begin{document}
\begin{abstract}
For a fixed projective K3 surface over a number field, we maximize
the order of the Galois invariants in the geometric Brauer group
over extensions of degree at most \(D\). We also maximize the order
of the arithmetic transcendental Brauer quotient. Let \(m\) be the dimension
of the transcendental Hodge structure over its full endomorphism field.
Each maximum is asymptotic to \(C D^{2/(m-1)}\) if this field is totally
real and to \(C D^{2/m}(\log\log D)^{1/m}\) if it is CM. The two
constants share a product over good primes. We express their ratio
by two attained maxima at finitely many exceptional primes. On the
Fermat quartic over \(\mathbb Q(\mu_8)\) the arithmetic maximum is
exactly \(1/64\) of the geometric maximum for every \(D\ge1\).
\end{abstract}
\maketitle

\section{How many classes can one extension fix?}

Let \(X/K\) be a smooth projective K3 surface over a number field.
Fix \(\bar K\subset\C\), write \(B=\Br(X_{\bar K})\) for the geometric
Brauer group and set \(G_L=\Gal(\bar K/L)\) for any finite extension
\(L/K\) in \(\bar K\). Each class of \(B\) is fixed over some such \(L\).
How large a subgroup can we fix if we bound the degree of a single
extension? For real \(D\ge1\) put
\[
             M_K(D)=\max_{[L:K]\le D}|B^{G_L}|.
\]
We allow non-Galois extensions. Finiteness for each \(D\) follows from
Orr and Skorobogatov \cite[Theorem~C]{OS}, even if one allows forms of
\(X\) over the extensions. We keep \(X\) fixed and ask for an asymptotic
equivalent as \(D\) tends to infinity.

Use the intersection form on \(H^2(X(\C),\Z(1))\) to define
\[
  N=\NS(X_{\bar K}),\qquad T=N^\perp,\qquad V=T\otimes\Q.
\]
Write \(t=\dim_{\Q}V=22-\operatorname{rk}N\),
\(E=\End_{\Hdg}(V)\) and \(m=\dim_E V\). The field \(E\) is totally
real or CM. Write \(\MT(V)\) for the Mumford--Tate group of the twisted
Hodge structure \(V\). We use Betti--\'etale comparison for the Galois
action on \(V\otimes\Q_\ell\). All logarithms are natural.

\begin{theorem}\label{th:main}
There is a constant \(0<C_{X/K}<\infty\) such that, as \(D\to\infty\),
\begin{equation}\label{eq:main}
 M_K(D)\sim C_{X/K}D^\beta(\log\log D)^\eta,\qquad
 \beta=\frac{t}{\dim\MT(V)}.
\end{equation}
The two possibilities for the exponents are
\[
 (\beta,\eta)=
 \begin{cases}
 (2/(m-1),0) &\text{if \(E\) is totally real, \(m\ge3\)},\\
 (2/m,1/m) &\text{if \(E\) is CM, \(m\ge1\)}.
 \end{cases}
\]
Let \(K^0\) be the smallest extension of \(K\) over which the Galois
image on \(V\otimes\Q_\ell\) lies in \(\MT(V)(\Q_\ell)\) for every
\(\ell\). Then \(h=[K^0:K]\) is finite. For all sufficiently large \(D\)
every maximizing extension contains \(K^0\), and
\(M_K(D)=M_{K^0}(D/h)\). Formula \eqref{eq:constant} gives \(C_{X/K}\)
in terms of the adelic image.
\end{theorem}

For geometric Picard rank one and \(E=\Q\) we get \(m=21\) and
growth \(C_{X/K}D^{1/10}\). It matters that \(E\) is the \emph{full}
endomorphism field. At the same transcendental rank, a cubic field would
give \(m=7\) and exponent \(1/3\). CM type means \(m=1\),
giving \(C_{X/K}D^2\log\log D\). For a CM field with \(m>1\), the unitary group
is noncommutative.

Which of the fixed classes come from \(X_L\)? Let \(\Br_1(X_L)\)
be the kernel of restriction to \(B\) and put
\[
       A_K(D)=\max_{[L:K]\le D}|\Br(X_L)/\Br_1(X_L)|.
\]
\begin{theorem}\label{th:descent}
With \(\delta_0=\exp(N^\vee/N)\), for every \(D\ge1\) we have
\(\delta_0^{-t}M_K(D)\le A_K(D)\le M_K(D)\). Moreover,
\[
 A_K(D)\sim C^{\rm ar}_{X/K}D^\beta(\log\log D)^\eta,\qquad
 \delta_0^{-t}\le C^{\rm ar}_{X/K}/C_{X/K}\le1 .
\]
For all sufficiently large \(D\) every maximizing extension contains
\(K^0\), and \(A_K(D)=A_{K^0}(D/h)\). Formula \eqref{eq:ar} gives
\(C^{\rm ar}_{X/K}\). The two constants share the same product
over the good primes. Their exceptional factors are
attained maxima, given by \eqref{eq:Cs} and \eqref{eq:armax} for
sufficiently large \(S\). If \(b\) is the denominator of \(\beta\),
then \((C^{\rm ar}_{X/K}/C_{X/K})^b\in\Q\).
\end{theorem}

On the Fermat quartic over \(\Q(\mu_8)\) we have
\(A_K(D)=M_K(D)/64\) for every \(D\ge1\) (Section~\ref{sec:descent}).
For both maxima, \(\beta\) is the least \(c\) for which a
bound \(O_{X/K,\varepsilon}(D^{c+\varepsilon})\) holds for every
\(\varepsilon>0\). The bound with \(\varepsilon=0\) holds at \(c=\beta\)
precisely in the totally real case.

\subsection*{Where the logarithm comes from}
The smallest extension fixing a finite subgroup has degree equal to
the index of its pointwise stabilizer. Consider first a surface of CM
type with imaginary quadratic endomorphism field. After a fixed base
change, at almost every split prime \(\ell\) the action on the two
coordinates of \(B[\ell]\) is
\[
                  (x,y)\longmapsto (ux,u^{-1}y),
                  \qquad u\in\F_\ell^\times.
\]
Fixing the first axis already fixes the second. Taking both gives
\(\ell^2\) classes at degree \(\ell-1\). Relative to the square of the
degree this gains \((1-1/\ell)^{-2}\). At a good inert prime the degree is
\(\ell+1\), so the analogous ratio is less than one. At either kind of
prime, each further full level multiplies the number of classes by
\(\ell^2\) and the degree by \(\ell\), leaving the ratio unchanged.

Two features persist at all sufficiently large primes. First, whole
local summands maximize the ratio of the number of classes to the
degree raised to \(\beta\). To see this for \emph{arbitrary} subgroups,
we measure the cost of each layer of their elementary divisors. Taking
only part of a summand in the first layer costs an extra power of the
prime, enough to absorb the error in estimating the stabilizer.
Second, the gains from whole summands can accumulate across primes.
In the unitary case a Mertens sum over
the split places gives the factor \((\log\log D)^{1/m}\). In the
orthogonal case the gains have a convergent product.

To get an equivalent for every large \(D\), we must also control the
degree left over after choosing the first layers. Increasing the depths
at two primes lets us approach \(D\) from below with arbitrarily small
relative error. Finally, the cost of the base change to
\(K^0\) matters. An extension missing \(K^0\) has a smaller exponent
because a Galois element outside the connected group cannot fix a
whole summand at any good prime.

For the arithmetic maximum, a bounded descent index alone gives
only two-sided bounds. We start with classes that already descend over
one field and divide out the gains at the primes they use. At fresh
good primes all fixed classes descend. Their orders multiply the old
order exactly, while the compositum costs at most the product of the
degrees. The two arithmetic bounds therefore give the same constant. An invariant
lift criterion then reduces the arithmetic optimization to the
exceptional primes.

\subsection*{Comparison with earlier bounds}
Le Fourn, Lombardo and Zywina \cite[Theorem~1.1]{LLZ} determine the
optimal degree exponent up to \(D^\varepsilon\) for torsion on a fixed
abelian variety satisfying the Mumford--Tate conjecture. We use their
pointwise stabilizer method. Their Proposition~3.5 already reduces
the characteristic-zero minimum to sums of isotypic components, and
Proposition~5.7 gives the fixed-prime index bound for a linear group
scheme of finite generic slope. Here we need all equality cases, the
exact finite group orders there, and a stronger estimate in the
presence of a fixing element outside the connected group. A bounded
loss at each prime would obscure even the logarithmic exponent.

For principal CM, where \(m=1\) and the integral Hodge endomorphism
ring is \(\OO_E\), Valloni \cite[Theorem~1.3]{Va} gives a finite list
containing the possible invariant groups for given \(K,E\).

Monnet \cite[Theorem~1.3]{Mo} gives an explicit upper bound for
the arithmetic quotient of these surfaces. His proof on p.~18 yields
the upper order in Theorem~\ref{th:descent}.

Write \(b=[L:\Q]\)
and let \(q_{\mathfrak p}\) denote the norm of a prime \(\mathfrak p\)
of \(E\). For some finite set \(\mathcal P\) of these primes he obtains
\[
 |\Br(X_L)/\Br_1(X_L)|\ll_E b^2\prod_{\mathfrak p\in\mathcal P}
 (1-q_{\mathfrak p}^{-1})^{-1},\qquad
 \prod_{\mathfrak p\in\mathcal P}(q_{\mathfrak p}-1)\ll_E b^2.
\]
For large \(b\), Mertens' theorem
\cite[Theorem~1]{GL} bounds the product of inverse factors through
norm \(\log b\) by \(O_E(\log\log b)\). There are
\(O_E(\log b/\log\log b)\) larger norms in the set, giving a bounded
remaining product. Our fixed-surface result gives a matching lower
bound, treats arbitrary integral orders, and identifies both
leading terms in every endomorphism type.

\section{The lattice and the Galois image}\label{sec:image}

\subsection{The degree as an index}
For a compact group \(J\) acting continuously on the discrete group \(B\)
and a finite subgroup \(H\subset B\), write \(J_{(H)}\) for the pointwise
stabilizer and \(I_J(H)=[J:J_{(H)}]\). We use the same notation on
primary parts and finite vector spaces. Let \(\Gamma\) be the image
of \(G_K\) on \(B\). The fixed field of the preimage of \(\Gamma_{(H)}\)
is the smallest field over which \(H\) is fixed. It has degree
\(I_\Gamma(H)\). Hence
\begin{equation}\label{eq:index}
     M_K(D)=\max\{|H|:H\subset B\text{ finite},\ I_\Gamma(H)\le D\}.
\end{equation}
The estimates below also prove finiteness directly. A uniform bound on
the orders of finite subgroups of a torsion abelian group bounds the
order of the group, since each finite subset generates a finite subgroup.

Write \(\Lambda=T^\vee=\Hom(T,\Z)\) and
\(\Lambda_\ell=\Lambda\otimes\Z_\ell\). The Kummer sequence gives
\(G_K\)-equivariant identifications
\begin{equation}\label{eq:dual}
 B[\ell^j]\simeq\Lambda_\ell/\ell^j\Lambda_\ell,\qquad
 B[\ell^\infty]\simeq(\Lambda_\ell\otimes\Q_\ell)/\Lambda_\ell.
\end{equation}
Indeed, pairing with \(T\) maps the unimodular cohomology lattice onto
\(T^\vee\) since \(T\) is primitive. Its kernel is \(N\) by primitivity
of divisor classes. Apply comparison and reduce modulo \(\ell^j\)
as in Orr, Skorobogatov and Zarhin \cite[(21)--(22)]{OSZ}. Sending
\(x\bmod\ell^j\) to \(x/\ell^j\) gives the compatible inclusions.
We identify \(V^\vee\) with \(V\) by the pairing but retain the dual
lattice, including at the primes of the discriminant.

\subsection{The connected action}
The twist in \(V\) gives weight zero. This Hodge structure is polarized
by the intersection pairing up to sign and is simple. Indeed a
decomposition into nonzero rational summands would leave one of them
without either of the conjugate extreme lines. Such a summand would be
algebraic by the Lefschetz \((1,1)\) theorem.

Let \(F=E\) in the totally real case and let \(F\) be the maximal real
subfield of \(E\) otherwise. By Zarhin's description \cite{Za}, in the
form given by Cadoret and Moonen \cite[proof of Proposition~6.2]{CM},
\[
 G=\MT(V)=\Res_{F/\Q} G_0,\qquad
 G_0=\begin{cases}
       \SO_E(V,\Psi)&\text{if \(E\) is totally real},\\
       \U_{E/F}(V,\Psi)&\text{if \(E\) is CM}.
     \end{cases}
\]
Here \(\Psi\) is symmetric or Hermitian, linear in the first variable,
with \(\Tr_{E/\Q}\Psi\) equal to the polarization. In the totally real
case \(m\ge3\). The extreme lines belong to the same real embedding,
so \(m\ge2\). If \(m=2\), each split \(\SO_2\) would preserve two
lines. Independent scalars on all those lines would give a commutant of
dimension at least \(2[E:\Q]\), whereas \(\End_G(V)=E\).
Put \(n=\dim_F V\), \(d=\dim G_0\) and
\[
  (n,d)=
  \begin{cases}
     (m,m(m-1)/2)&\text{in the orthogonal case},\\
     (2m,m^2)&\text{in the unitary case},
  \end{cases}
  \qquad
  \alpha=\frac dn=\frac{\dim G}{t}=\frac1\beta.
\]

Via \eqref{eq:dual} view \(\Gamma\) as a subgroup of
\(\prod_\ell\GL(\Lambda_\ell)\). Define
\[
 P_\ell=G(\Q_\ell)\cap\GL(\Lambda_\ell),\qquad
 P=\prod_\ell P_\ell,\qquad
 \Gamma^0=\Gamma\cap P,\qquad h=[\Gamma:\Gamma^0].
\]
Cadoret and Moonen \cite[Theorem~6.6]{CM} show that on the full
\emph{twisted} second cohomology of a K3 surface over a finitely
generated subfield of \(\C\) over \(\Q\), a finite-index subgroup of
the image is open in the integral adelic Mumford--Tate group.
The latter acts trivially on \(N_\Q\). Replacing the cohomology lattice
by \(N\oplus T\), then \(T\) by \(\Lambda\), preserves commensurability
of the stabilizers. Indeed the orbit of a commensurable lattice lies
between two fixed scalar multiples of the original lattice, so is
finite. It follows that \(h<\infty\) and \(\Gamma^0\) is open in \(P\).

The field \(K^0\) of Theorem~\ref{th:main} is exactly the fixed
field of the preimage of \(\Gamma^0\), so \([K^0:K]=h\).
For some finite set \(S\) of rational primes,
\begin{equation}\label{eq:product}
 \Gamma^0=\Gamma_S\times\prod_{\ell\notin S}P_\ell,\qquad
 \left[\prod_{\ell\in S}P_\ell:\Gamma_S\right]<\infty .
\end{equation}
Indeed an open subgroup contains a neighborhood of the identity
unrestricted outside a finite set. We will enlarge \(S\) finitely
often, taking \(\Gamma_S\) to be the new projection each time.

Include in \(S\) the prime 2 and the primes ramified in \(E\).
Choose an \(E\)-basis of \(V\) and exclude also the primes where
\(\Lambda\) differs locally from the free \(\OO_E\)-lattice in this
basis or where the matrix of \(\Psi\) or its inverse is nonintegral.
Then for \(\ell\notin S\),
\[
          P_\ell=\prod_{v\mid\ell}P_v,\qquad
          P_v=G_0(\OO_{F_v}).
\]
Here \(v\) runs through the places of \(F\) over \(\ell\) and we use
the integral isometry groups of the indicated forms, with determinant
one in the orthogonal case. Put \(k_v=\OO_{F_v}/\ell\OO_{F_v}\) and
\(q_v=|k_v|\). A \emph{\(v\)-block} is the full summand of the lattice
or its reduction belonging to \(v\). In the unitary case it has rank
\(2m\) over \(\OO_{F_v}\) before reduction, including when \(v\)
splits in \(E\). In that case the two summands over \(E\) are paired
by the form, and \(P_v\) acts by a matrix and its inverse transpose.

\section{Which subspaces have the smallest cost?}\label{sec:rank}

Work first over an algebraically closed field of characteristic zero
or over \(\overline{\F}_\ell\) for \(\ell\notin S\). The summands
are indexed by embeddings of \(F\) in characteristic zero and by maps
\(\OO_F/\ell\to\overline{\F}_\ell\) in residue characteristic,
with one group factor per summand. We call such a summand an
\emph{absolute block}. It is
the standard module of \(\SO_m\) or the pair \(U\oplus U^*\) for
\(\GL(U)\), where \(\dim U=m\). For a subspace \(W\) of the ambient
space \(V'\) set
\[
 c(W)=\operatorname{rank}\bigl(\gLie\longrightarrow\Hom(W,V'),
                  \ A\longmapsto A|_W\bigr),
\]
where \(\gLie\) is the Lie algebra of the product. The same definition
works before scalar extension since the rank is unchanged.

\begin{lemma}\label{lem:rank}
We have \(c(W)\ge\alpha\dim W\), with equality exactly for direct
sums of absolute blocks, including the zero space. In every other case
\(c(W)\ge\alpha\dim W+1/2\).
\end{lemma}
\begin{proof}
In one orthogonal block let \(r=\dim W\). Pairing a skew endomorphism
with the form identifies the kernel of restriction with the alternating
forms on \(V'/W\). This works also for degenerate \(W\). Thus
\begin{equation}\label{eq:orth}
 c(W)=\binom m2-\binom{m-r}2=\frac{r(2m-r-1)}2,\qquad
 c(W)-\alpha r=\frac{r(m-r)}2.
\end{equation}
In a unitary block let \(A\subset U\) and \(A'\subset U^*\) be the
two projections of \(W\), of dimensions \(a,b\). A Lie algebra element
acts by \(Y\) and \(-Y^{\mathsf t}\). Killing \(W\) is equivalent to
\(Y\) factoring through \(U/A\) with image in the annihilator of \(A'\).
Consequently
\begin{equation}\label{eq:unitary}
 c(W)=m(a+b)-ab,\qquad
 c(W)-\frac m2(a+b)=\frac{a(m-b)+b(m-a)}2 .
\end{equation}
The excess on the right vanishes only for \((a,b)=(0,0)\) or \((m,m)\).
One also needs \(\dim W=a+b\) for equality, so even a graph projecting
onto both summands cannot give equality.

In a product, the kernel consists of the independent kernels on the
projections of \(W\). Thus ranks add, and the sum of the projection
dimensions is at least \(\dim W\), with equality just for a direct sum.
All excesses are half-integral.
\end{proof}

Over \(\F_\ell\) the equality spaces are precisely sums of \(v\)-blocks.
Indeed Frobenius permutes the absolute blocks in orbits indexed by
\(v\mid\ell\). A unitary pair stays a single block in this assertion
even when the two halves are individually defined over the residue field.

\section{The cost of unequal torsion levels}\label{sec:good}

For each \(\ell\), write \(H_\ell\) for the primary part of a finite
\(H\subset B\). By elementary divisors we can choose a basis
\(x_1,\ldots,x_t\) of \(\Lambda_\ell\) and integers
\(e_1\ge\cdots\ge e_t\ge0\) such that \(H_\ell\) is generated by
the classes of \(x_i/\ell^{e_i}\) in \eqref{eq:dual}. Put
\[
 W_j=\langle\bar x_i:e_i\ge j\rangle_{\F_\ell},\qquad
 r_j=\dim W_j,\qquad
 |H_\ell|=\ell^{\sum_i e_i}=\ell^{\sum_{j\ge1}r_j}.
\]
We impose no stability under the endomorphism ring. In particular
the \(W_j\) may mix different \(v\)-blocks.

\begin{lemma}\label{lem:flag}
Let \(\ell\notin S\) and let \(R_\ell=\prod_{v\mid\ell}G_0(k_v)\)
act on \(\Lambda_\ell/\ell\Lambda_\ell\). Then
\begin{align}
 I_{P_\ell}(H_\ell)&\ge
 I_{R_\ell}(W_1)\,\ell^{\sum_{j\ge2}c(W_j)},\label{eq:flag}\\
 I_{R_\ell}(W)&\ge (1-O_t(1/\ell))\,\ell^{c(W)}
       \quad\text{for every subspace \(W\)}.\label{eq:res}
\end{align}
\end{lemma}
\begin{proof}
Reduction onto \(R_\ell\) is surjective. Indeed if a lift \(g\) has
\(g^*Jg=J+\ell^i B_0\) with \(i\ge1\) for a Gram matrix \(J\),
multiply on the right by \(1-\ell^i J^{-1}B_0/2\) and iterate.
Here \(*\) includes conjugation for Hermitian forms. The determinant
of an orthogonal lift is one if it is one modulo the odd prime \(\ell\).
This also shows that the quotient of successive congruence kernels at
depths \(i,i+1\) is the entire residue Lie algebra under
\(1+\ell^i A\mapsto\bar A\). Indeed any skew adjoint residue matrix
gives an isometry modulo \(\ell^{i+1}\) in this way.

The image of the stabilizer modulo \(\ell\) fixes \(W_1\) pointwise.
Its intersection with the depth \(i\) kernel maps to matrices killing
\(W_{i+1}\). Multiplying these lower bounds for the indices in the
filtration gives \eqref{eq:flag}. Surjectivity for the stabilizer is
unnecessary.

For \eqref{eq:res} choose an \(\F_\ell\)-linear complement \(C\)
to the kernel of restriction to \(W\) in the Lie algebra. We will
construct nearly \(\ell^{\dim C}\) distinct restrictions to \(W\).
For \(A\in C\) with \(1-A\) invertible use the Cayley transform
\[
                         g_A=(1+A)(1-A)^{-1}.
\]
It is an isometry, of determinant one in each orthogonal factor since
\(\det(1+A)=\det(1-A)\) there by skew adjointness. Now
\(A(1+g_A)=g_A-1\). Given \(g_A|_W\), this equation determines
\(A\in C\) uniquely whenever the map
\[
    C\longrightarrow\Hom(W,\Lambda_\ell/\ell\Lambda_\ell),\qquad
    Y\longmapsto Y(1+g_A)|_W
\]
is injective. At \(A=0\) this map is twice the restriction map, hence
has a nonzero maximal minor. Clear its denominators and multiply by
\(\det(1-A)\). The resulting polynomial on \(C\) is nonzero at zero
and has degree bounded in terms of \(t\), by the adjugate formula.
A nonzero polynomial of degree \(b\) in \(c>0\) variables has
at most \(b\ell^{c-1}\) zeros over \(\F_\ell\), by induction on \(c\).
Thus all but \(O_t(\ell^{\dim C-1})\) points give distinct restrictions.
They are counted by the index, and the case \(C=0\) is immediate.
\end{proof}

For example, when \(E=\Q\), formula \eqref{eq:orth} gives
\[
 \sum_{j\ge1}c(W_j)=\sum_{i=1}^m(m-i)e_i
 =\frac{m-1}{2}\sum_i e_i+\frac12\sum_{i<k}(e_i-e_k).
\]
Indeed the \(i\)-th dimension of a layer adds \(m-i\) to its cost.
For \(m=21\) the first term is \(10\log_\ell|H_\ell|\). The second
measures exactly the excess in the rank sum from unequal depths,
including the zero exponents.

\subsection{The finite group orders}
Set \(a_v=|G_0(k_v)|/q_v^d\). Taking the entire level \(k\ge1\) in a
\(v\)-block means taking all elements there killed by \(\ell^k\).
By the successive quotients in Lemma~\ref{lem:flag}, this gives
\begin{equation}\label{eq:whole}
       \text{order }q_v^{kn},\qquad
       \text{index }a_v q_v^{kd},\qquad
       \frac{\text{order}}{\text{index}^{\beta}}=a_v^{-\beta}.
\end{equation}
In particular the normalized order matters just once at a given place.
For \(q=q_v\) the factors are
\begin{equation}\label{eq:orders}
\begin{array}{ll}
 \SO_{2s+1} & \displaystyle\prod_{i=1}^s(1-q^{-2i}),\\[4pt]
 \SO_{2s}^{\pm} & \displaystyle(1\mp q^{-s})\prod_{i=1}^{s-1}(1-q^{-2i}),\\[4pt]
 \GL_m\ \text{(split)} & \displaystyle\prod_{i=1}^m(1-q^{-i}),\\[4pt]
 \U_m\ \text{(inert)} & \displaystyle\prod_{i=1}^m(1-(-1)^i q^{-i}).
\end{array}
\end{equation}
The plus sign labels split even orthogonal spaces.

Here are counts verifying the normalizations. In the split unitary
case count successive independent columns. In the inert case an
orthonormal basis exists by surjectivity of the finite field norm.
If \(u_j\) counts norm-one vectors in dimension \(j\), the last
coordinate has \(q+1\) choices for each nonzero prescribed norm and
one for zero. Hence \(u_0=0\) and
\[
       u_j=(q+1)q^{2j-2}-q u_{j-1}=q^{j-1}(q^j-(-1)^j).
\]
The product of these counts gives the unitary order.

In an orthogonal space of dimension \(j\ge3\), diagonalize three
coordinates and set the third to one. The two sets of possible
values obtained by moving the second square to the other side each
have size \((q+1)/2\), so an isotropic vector exists. Split off a
hyperbolic plane and count all zeros of \(xy+Q'(z)\), including zero.
Their number satisfies \(z_j=qz_{j-2}+(q-1)q^{j-2}\), starting with
\(z_1=1\) and \(z_2=2q-1\) or \(1\) in the split or nonsplit case.
For a nonzero isotropic first vector, an isotropic partner with pairing
one has \(q^{j-2}\) choices. The complementary coordinates are free
and the last coefficient is forced. The special group is transitive
on these pairs. To see this, match their sums and differences, which
are orthogonal vectors of prescribed nonzero norms. Vectors of equal nonzero norm
can be matched by reflection in their difference, or, if that has
zero norm, by reflections in their sum and in the target. For the
second vector work in the perpendicular space of the first. Adjust
the determinant by a reflection in the remaining space if necessary.
Thus the order is \((z_j-1)q^{j-2}\) times the special group order
in the complement. The initial orders are \(1\) in dimension one
and \(q-1,q+1\) in dimension two. In the split plane one scales the
isotropic axes inversely, and in the anisotropic plane, a scaled norm
form, the image of \(1\) determines a norm-one multiplier. Substituting
in the recursion gives the first two lines of \eqref{eq:orders}.

\begin{proposition}\label{prop:gain}
After enlarging \(S\), at every \(\ell\notin S\) we have
\begin{equation}\label{eq:gain}
 \frac{|H_\ell|}{I_{P_\ell}(H_\ell)^\beta}
       \le \prod_{v\mid\ell}\max(1,a_v^{-\beta}).
\end{equation}
The right side is attained. If \(W_1\) is a sum of \(v\)-blocks,
only the blocks in that sum need be included on the right.
Otherwise the ratio is at most one.
\end{proposition}
\begin{proof}
In the latter case the excess \(1/2\) from Lemma~\ref{lem:rank}
absorbs the factor \(1-O_t(1/\ell)\) in \eqref{eq:res} for all
sufficiently large \(\ell\). Every deeper layer has nonnegative excess.
For a sum of blocks, faithfulness on each block gives
\(I_{R_\ell}(W_1)=\prod_{v\ \mathrm{in\ the\ sum}}a_vq_v^d\).
Apply \eqref{eq:flag} to the deeper layers. Finally \eqref{eq:whole}
gives equality on taking level one precisely where \(a_v<1\).
\end{proof}

In the orthogonal case every \(a_v<1\) and \(a_v=1+O_m(q_v^{-2})\).
Indeed even dimension starts at four, and in the nonsplit case
\((1+q^{-s})(1-q^{-2})\le1-q^{-4}\). In the unitary case the split
and inert orders are respectively
\(1-q_v^{-1}+O_m(q_v^{-2})\) and \(1+q_v^{-1}+O_m(q_v^{-2})\).
Thus outside a finite set the places with \(a_v<1\) in this case
are exactly the split ones.

\section{Components and exceptional primes}\label{sec:comp}

Suppose a single element \(\sigma\in\Gamma\setminus\Gamma^0\) fixes \(H\)
pointwise. To increase the lower bound for the index we need a strict
inequality in Lemma~\ref{lem:rank} wherever \(H\) is large. The
definition of \(\Gamma^0\) tells us only that \(\sigma_\ell\) falls
outside \(G(\Q_\ell)\) at \emph{some} prime. We need an obstruction
on \emph{each} absolute block at \emph{every} prime.

\begin{lemma}\label{lem:sign}
For \(\sigma\in\Gamma\setminus\Gamma^0\), no absolute block is fixed
pointwise by \(\sigma_\ell\) over \(\overline{\Q}_\ell\), for any
\(\ell\). The same holds for its reduction over
\(\overline{\F}_\ell\) for \(\ell\notin S\).
\end{lemma}
\begin{proof}
Let \(w\) be a rational Hodge tensor in \(V\) and its dual. Use
the pairing to identify duals and the K\"unneth decomposition to view
\(w\) as a Hodge class in \(H^{2j}(X(\C)^j,\Q(j))\), where \(j\)
is its tensor degree. Work over the algebraically closed field
\(\bar K\) with our chosen embedding into \(\C\). The motive of
\(X_{\bar K}\) belongs to the category generated by abelian varieties
and Artin motives for absolute Hodge cycles, by Deligne and Milne
\cite[Proposition~6.26(d)]{DM}. The same holds for its powers.
Full faithfulness of Betti realization over \(\bar K\)
\cite[Theorem~6.25 and Corollary~6.27]{DM} therefore gives an
absolute Hodge class over \(\bar K\) realizing \(w\).

Since \(X^j\) is defined over \(K\), a lift of \(\sigma\) to \(G_K\)
acts on this rational space of absolute classes
\cite[Proposition~2.9(b)]{De}. Its translate has one rational Betti
realization \(w'\) whose comparisons at \emph{all} primes are the
translates \(\sigma_\ell w_\ell\) of the original realizations
\cite[Theorem~6.7(g)]{DM}. The projection onto \(V\) along \(N_\Q\)
is given by the intersection pairing on divisor classes and is
Galois invariant. Hence \(w'\) belongs to the same tensor space on
\(V\).

Apply this first to \(E\subset\End(V)\). Conjugation by \(\sigma_\ell\)
on \(E\otimes\Q_\ell\) is induced by one automorphism \(\tau\) of
the field \(E\), since conjugation preserves sums and products.
If \(\tau\ne1\), it permutes the embeddings of \(E\) without a fixed
point. Thus no summand indexed by an embedding can be fixed pointwise,
even if \(\tau\) interchanges the two halves of one unitary block.
The same reasoning works modulo \(\ell\notin S\). The lattice is
then free over \(\OO_E\otimes\Z_\ell\), and unramifiedness identifies
the embeddings into \(\overline{\Q}_\ell\) with the residue maps
\(\OO_E/\ell\to\overline{\F}_\ell\) by reduction.

Now suppose \(\tau=1\). Applying invariance of the polarization to
\(ax,y\) for every \(a\in E\) shows that \(\sigma_\ell\) preserves
\(\Psi\), by nondegeneracy of the field trace. In the unitary case
this places \(\sigma\) in \(\Gamma^0\). In the orthogonal case one
must still exclude different determinant signs at different places.

Choose an \(E\)-basis \(u=(u_1,\ldots,u_m)\) and let
\(\Delta:V^m\to E\) be its determinant form, with \(\Delta(u)=1\).
For each \(\lambda\) in a rational basis of \(\Hom_\Q(E,\Q)\),
the multilinear form \(\lambda\circ\Delta\) is \(G\)-invariant,
hence a rational Hodge tensor. Its translate by \(\sigma^{-1}\)
evaluated on \(u\) is a rational number whose value at every prime is
\[
  (\lambda\otimes1)\bigl(\Delta_\ell(\sigma_\ell u_1,\ldots,
              \sigma_\ell u_m)\bigr)
   =(\lambda\otimes1)\bigl(\det_{E\otimes\Q_\ell}\sigma_\ell\bigr).
\]
These coordinates define a single element of \(E\) inducing all the
determinants. Its square is one, so it is \(1\) or \(-1\) in the
field \(E\). The first choice gives \(\sigma\in\Gamma^0\). The second
gives determinant \(-1\) on every absolute block, also after reduction
outside \(S\) since \(2\in S\).
\end{proof}

\subsection{An estimate on an arbitrary integral lattice}
At primes in \(S\), use ranks over \(\Q_\ell\) to retain the
determinant sign even at \(2\).

\begin{lemma}\label{lem:fixed}
At each fixed prime \(\ell\), including \(2\), every finite
\(H_\ell\subset B[\ell^\infty]\) satisfies
\(I_{P_\ell}(H_\ell)\gg_{X,\ell}|H_\ell|^\alpha\).
Let \(C\subset\GL(\Lambda_\ell)\) be compact and suppose no element
of \(C\) fixes an absolute block pointwise over \(\overline{\Q}_\ell\).
If some element of \(C\) fixes \(H_\ell\) pointwise, then
\(I_{P_\ell}(H_\ell)\gg_{X,\ell,C}|H_\ell|^{\alpha+1/(2t)}\).
\end{lemma}
\begin{proof}
Let \(\LL=\Lie(G)(\Q_\ell)\cap\End_{\Z_\ell}(\Lambda_\ell)\),
\(u=v_\ell(2)\), and fix \(s=2\). The Cayley map
\(A\mapsto g_A=(1+A)(1-A)^{-1}\) bijects \(\ell^s\LL\) with the kernel of
reduction in \(P_\ell\) modulo \(\ell^{s+u}\). Indeed the inverse
\((g-1)(g+1)^{-1}\) is skew adjoint and \(E\)-linear, and
\((g+1)/2\) is an integral unit at this depth. Conversely the
transform preserves \(\Psi\) and has the required determinant.
For \(A,B'\in\ell^s\LL\) one has
\[
   g_A-g_{B'}=2(1-A)^{-1}(A-B')(1-B')^{-1}.
\]
Thus congruence modulo \(\ell^j\) on the lattice corresponds exactly
to congruence modulo \(\ell^{j+u}\) on the group for \(j\ge s\).
We may compute proportions additively by reducing sufficiently deep.
In the notation of Section~\ref{sec:good} the fixing conditions become
\begin{equation}\label{eq:cayley}
       2Ax_i\in\ell^{e_i}\Lambda_\ell\quad(1\le i\le t),
\end{equation}
since \(g_A-1=(1-A)^{-1}2A\).

Fix a reference basis \(z=(z_1,\ldots,z_t)\) of \(\Lambda_\ell\)
and a prefix length \(0\le k\le t\). Put \(R_0=0\) and let \(R_i\)
be the characteristic-zero restriction rank on the span of
\(z_1,\ldots,z_i\). For all bases \(x\) sufficiently close to \(z\),
\begin{equation}\label{eq:rows}
 \log_\ell I_{P_\ell}(H_\ell)
 \ \ge\ \sum_{i=1}^k(R_i-R_{i-1})e_i-O_{z,k,\ell}(1).
\end{equation}
To see this, take the coordinate rows of \(A\mapsto Az_i\) on
\(\LL\) in order, retaining \(R_i-R_{i-1}\) new independent rows at
step \(i\le k\). Complete them to a square matrix of full rank using
integral coordinate functionals on \(\LL\). Replacing \(z_i\) by
\(x_i\) nearby leaves the determinant valuation unchanged. Thus the
image of \(\ell^s\LL\) has bounded index in the target coordinate
lattice. Each retained coordinate at step \(i\) must be divisible by
\(\ell^{\max(0,e_i-u)}\) by \eqref{eq:cayley}. The product of these
moduli divided by the bounded index is a lower bound for the index of
the conditions. Restricting to the congruence kernel only decreases
the index, proving \eqref{eq:rows}.

If \(R_i\ge\gamma i\) for \(1\le i\le k\), summation by parts gives
\[
 \sum_{i=1}^k(R_i-R_{i-1})e_i
   =\sum_{i=1}^{k-1} R_i(e_i-e_{i+1})+R_k e_k
   \ \ge\ \gamma\sum_{i=1}^k e_i
\]
for \(k>0\), with the empty case immediate. Taking \(k=t\) and
\(\gamma=\alpha\) works at every reference basis by Lemma~\ref{lem:rank}.
Compactness of the basis space \(\GL_t(\Z_\ell)\) gives a finite
subcover of the neighborhoods in \eqref{eq:rows}.

For the stronger assertion use the compact space
\(\GL_t(\Z_\ell)\times C\).
At a reference pair \((z,g)\), take \(k\) maximal such that
\(gz_i=z_i\) for \(1\le i\le k\). By the hypothesis on \(C\)
no nonzero prefix up to \(k\) can span a sum of absolute blocks. Thus \(R_i\ge\alpha i+1/2\ge(\alpha+1/(2t))i\)
for those prefixes. If \(k<t\), a nonzero coordinate of
\((g-1)z_{k+1}\) has finite valuation, constant on a
neighborhood of the pair. For any nearby pair fixing the corresponding
\(H_\ell\), this bounds \(e_{k+1}\) and hence all subsequent exponents.
Apply \eqref{eq:rows} to the prefix and again take a finite subcover.
\end{proof}

\begin{proposition}\label{prop:strict}
If \(\Gamma_{(H)}\) meets \(\Gamma\setminus\Gamma^0\), then
\[
                 I_{\Gamma^0}(H)\gg_{X/K}|H|^{\alpha+1/(4t)}.
\]
\end{proposition}
\begin{proof}
Take such a fixing element. At \(\ell\notin S\) its reduction fixes
each \(W_j\) pointwise. By Lemmas~\ref{lem:sign} and~\ref{lem:rank}
every nonzero layer satisfies \(c(W_j)\ge\alpha r_j+1/2\).
Enlarge \(S\) so the factor in \eqref{eq:res} is at least
\(\ell^{-1/4}\). As \(r_j\le t\), \eqref{eq:flag} gives
\(I_{P_\ell}(H_\ell)\ge|H_\ell|^{\alpha+1/(4t)}\) with constant one.
At the remaining primes apply Lemma~\ref{lem:fixed} with \(C\) the
projection of \(\Gamma\setminus\Gamma^0\). This set is compact since
\(\Gamma^0\) is closed of finite index in \(\Gamma\), hence open,
and Lemma~\ref{lem:sign} gives the required obstruction.
Multiply the bounds using \eqref{eq:product}. Passing to a subgroup of index \(J\) reduces
an orbit size by at most \(J\), so the finite index at \(S\) is absorbed
in the implied constant.
\end{proof}

\section{The geometric constant}\label{sec:constant}

Enlarge \(S\) once more so that for all \(v\) away from \(S\),
\(a_vq_v^d\ge q_v^{d/2}\) and the sign of \(a_v-1\) is as in
Section~\ref{sec:good}. Write \(v\nmid S\) for such places of \(F\).
Define
\begin{equation}\label{eq:Cs}
 C_S=\sup_{H_S}\frac{|H_S|}{I_{\Gamma_S}(H_S)^\beta},\qquad
 A(y)=\prod_{\substack{v\nmid S\\q_v\le y}}\max(1,a_v^{-\beta}).
\end{equation}
The supremum runs over finite subgroups of \(B\) supported on \(S\).
It includes all possible dependencies in the image at these primes.
By Lemma~\ref{lem:fixed} and the finite index in \eqref{eq:product},
\(1\le C_S<\infty\).

\begin{lemma}\label{lem:mertens}
The limit
\[
           A_*=\lim_{y\to\infty}\frac{A(y)}{(\log y)^\eta}
\]
exists in \((0,\infty)\). In both cases there are places with
\(a_v<1\) over infinitely many rational primes.
\end{lemma}
\begin{proof}
For the orthogonal groups this follows from \(0<a_v<1\) and absolute
convergence of \(\sum_v q_v^{-2}\). For the unitary groups only split
places of \(E/F\) contribute. Apply the prime ideal Mertens theorem
of Garcia and Lee \cite[Theorem~1, (B1)--(B2)]{GL} to the \emph{CM
field \(E\)}, of degree at least two. The sum of reciprocal prime ideal
norms through \(y\) is \(\log\log y+c_E+o(1)\). A split place \(v\)
contributes \(2/q_v\) when \(q_v\le y\), and an inert place contributes
\(1/q_v^2\) when \(q_v^2\le y\). The latter sum converges and only
finitely many places were excluded. By \eqref{eq:orders},
\[
 \log A(y)
  =\beta\sum_{\substack{v\nmid S,\ q_v\le y\\v\ \mathrm{split}}}
       \frac1{q_v}+c'+o(1)
  =\frac{\beta}{2}\log\log y+c''+o(1).
\]
Here the quadratic and higher terms of the logarithms contribute a
convergent sum. This proves both assertions since \(\beta/2=1/m\).
\end{proof}

\begin{proposition}\label{prop:conn}
Over \(K^0\) the maximum satisfies
\[
             M_{K^0}(D)\sim C_S A_* D^\beta(\log\log D)^\eta .
\]
\end{proposition}
\begin{proof}
We first bound the possible contribution of places of large norm.
For \(I_{\Gamma^0}(H)\le D\) write \(H_S=\bigoplus_{\ell\in S}H_\ell\).
There is an exact factorization
\[
 I_{\Gamma^0}(H)=I_{\Gamma_S}(H_S)
                   \prod_{\ell\notin S} I_{P_\ell}(H_\ell)
\]
by primary decomposition and \eqref{eq:product}. At a prime where
\(W_1\) is a sum of blocks, select those blocks in the sum with
\(a_v<1\). Select none at all other primes. Proposition~\ref{prop:gain}
bounds the ratio \(|H|/I_{\Gamma^0}(H)^\beta\) by \(C_S\) times the
product of \(a_v^{-\beta}\) over the selected places. At the same
time \eqref{eq:flag} charges at least \(q_v^{d/2}\) per selected place,
so
\[
       \sum_{v\ \mathrm{selected}}\log q_v\le \frac{2}{d}\log D.
\]
There are \(O(\log D/\log\log D)\) selected places with \(q_v>\log D\).
Their total contribution to the logarithm of the ratio is at most
\(O(1/\log\log D)\), since \(-\log a_v=O_m(1/q_v)\) there. Hence
\[
             |H|\le (1+o(1))C_S A(\log D)D^\beta
\]
uniformly in \(H\), proving the upper bound. This argument bounds all
finite subgroups for any fixed degree limit by increasing that limit
if necessary. It applies also to \(I_\Gamma(H)\le D\), since
\(I_{\Gamma^0}(H)\le I_\Gamma(H)\).

For the lower bound fix \(\varepsilon>0\). Choose \(H_S\) with ratio
at least \(e^{-\varepsilon}C_S\). Outside \(S\) take level one on
every block with \(a_v<1\) and
\[
                       q_v\le y=\frac{\log D}{(\log\log D)^2}.
\]
Let \(I_0\) be the index of the resulting subgroup's pointwise
stabilizer in \(\Gamma^0\). Its ratio in \eqref{eq:Cs}, now using
the full group \(\Gamma^0\), is at least
\(e^{-\varepsilon}C_S A(y)\) by \eqref{eq:whole}. Since there are
at most \([F:\Q]\) places over each rational prime,
\[
            \log I_0=O_{X,H_S}(1+y\log y)=o(\log D),
            \qquad \log y\sim\log\log D.
\]
The first layers already give \(A(y)\sim A(\log D)\), yet their
combined degree is only \(D^{o(1)}\).

Choose two fixed places \(v_1,v_2\) as in Lemma~\ref{lem:mertens}
above distinct rational primes. Both occur in our subgroup for large
\(D\). Each increase in depth there adds
\(a=d\log q_{v_1}\) or \(b=d\log q_{v_2}\) to the logarithm of the
index without changing the ratio. Unique factorization makes \(a/b\)
irrational. For all sufficiently large \(R\) there exist nonnegative
integers \(i,j\) such that
\[
                        R-\varepsilon\le ia+jb\le R .
\]
Indeed, finitely many nonnegative multiples of \(a\) modulo \(b\)
have cyclic gaps less than \(\varepsilon\). To see this, pigeonhole
the residues to find a positive multiple within \(\varepsilon\) of
zero on the circle. Repeating that multiple traverses the circle in
steps of this size in one direction. Choose the residue immediately
preceding \(R\bmod b\), allowing equality. Once \(R\) exceeds all
the finitely many representatives \(ia\), one can add a nonnegative
multiple of \(b\) as required.

Apply this to \(R=\log(D/I_0)\), which tends to infinity. The final
index lies between \(e^{-\varepsilon}D\) and \(D\). Therefore
\[
        M_{K^0}(D)\ge e^{-(1+\beta)\varepsilon}C_S A(y)D^\beta.
\]
Take the lower limit using Lemma~\ref{lem:mertens}, then let
\(\varepsilon\) tend to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
If \(L\) does not contain \(K^0\), the image of \(G_L\) meets
\(\Gamma\setminus\Gamma^0\). Apply Proposition~\ref{prop:strict} to
\(H=B^{G_L}\), which has \(I_{\Gamma^0}(H)\le [L:K]\). It gives
\[
        |B^{G_L}|\ll_{X/K}[L:K]^{1/(\alpha+1/(4t))}.
\]
The exponent is strictly less than \(\beta\). Extensions containing
\(K^0\) already give \(M_{K^0}(D/h)\), which dominates this bound
by Proposition~\ref{prop:conn}. Hence every maximizing extension
contains \(K^0\) once \(D\) is sufficiently large, and
\begin{equation}\label{eq:constant}
 M_K(D)=M_{K^0}(D/h)\quad(D\gg_{X/K}1),\qquad
 C_{X/K}=h^{-\beta}C_S A_* .
\end{equation}
This proves \eqref{eq:main}. Enlarging \(S\) leaves the formula unchanged.
Moving a prime into \(S\) multiplies \(C_S\) by the maximum in
\eqref{eq:gain} and divides \(A_*\) by the same factor.
\end{proof}

\section{The arithmetic constant}\label{sec:descent}

Write \(\mathcal A(L)=\operatorname{im}(\Br(X_L)\to B)\).
By Colliot-Th\'el\`ene and Skorobogatov \cite[Proposition~5.1]{CTS},
\(B^{G_L}/\mathcal A(L)\) has exponent dividing \(\delta_0\) and
order dividing \(\delta_0^t\). Their cohomological injectivity hypothesis
holds over every number field \(L\), and the geometric lattice stays
the same. This gives the inequalities in Theorem~\ref{th:descent}
for every \(D\). Include all prime divisors of \(\delta_0\) in \(S\).
At each prime outside \(S\), every invariant primary class descends.

\subsection{Starting with classes that have descended}
For a finite subgroup \(H\subset B\) put
\[
  \mathcal P(H)=\{\ell\notin S:H_\ell\ne0\},\qquad
  g_\ell=\prod_{v\mid\ell}\max(1,a_v^{-\beta}).
\]
Our formula for the arithmetic constant is
\begin{equation}\label{eq:ar}
 C^{\rm ar}_{X/K}=h^{-\beta}C^{\rm ar}_S A_*,\qquad
 C^{\rm ar}_S=\sup_{\substack{L/K^0\ \mathrm{finite}\\H\subset\mathcal A(L)}}
    \frac{|H|}{[L:K^0]^\beta\prod_{\ell\in\mathcal P(H)}g_\ell}.
\end{equation}
We charge the full gain at a rational prime even if \(H\) uses only
part of one block above it. This lets us omit that prime altogether
when extending \(L\).

\begin{proof}[Proof of the asymptotic in Theorem~\ref{th:descent}]
The trivial subgroup over \(K^0\) gives \(C^{\rm ar}_S\ge1\).
Since \(I_{\Gamma^0}(H)\le[L:K^0]\), the index factorization in
Proposition~\ref{prop:conn} and \eqref{eq:gain} give
\(C^{\rm ar}_S\le C_S\). For \([L:K^0]\le D\) we have
\[
 \sum_{\ell\in\mathcal P(H)}\ \sum_{v\mid\ell}\log q_v
 \le [F:\Q]\log|H|\ll_{X/K}\log D
\]
by Theorem~\ref{th:main}, since each such \(\ell\) divides \(|H|\).
Only \(O(\log D/\log\log D)\) of these places have \(q_v>\log D\),
each contributing \(O(1/\log D)\) to the logarithm of the product.
Taking \(H=\mathcal A(L)\) in \eqref{eq:ar} therefore gives
\[
 A_{K^0}(D)\le(1+o(1))C^{\rm ar}_S D^\beta A(\log D).
\]

Conversely fix a pair \(L,H\) with ratio at least
\(e^{-\varepsilon}C^{\rm ar}_S\). Set \(D'=D/[L:K^0]\) and
\(y=\log D'/(\log\log D')^2\). Use the lower construction in
Proposition~\ref{prop:conn} with budget \(D'\), trivial exceptional
subgroup and all primes in \(\mathcal P(H)\) omitted. Write \(U\)
for the new subgroup and \(L_U/K^0\) for its pointwise fixing field.
For all sufficiently large \(D\),
\[
 e^{-\varepsilon}D'\le [L_U:K^0]\le D',\qquad
 \frac{|U|}{[L_U:K^0]^\beta}
       =\frac{A(y)}{\prod_{\ell\in\mathcal P(H)}g_\ell}.
\]
Indeed every omitted favorable place eventually lies below the cutoff,
and two favorable places over distinct remaining primes still suffice
for the depth adjustment by Lemma~\ref{lem:mertens}.

Restriction preserves \(H\) inside \(B\), and \(U\) descends over
\(L_U\) by the choice of \(S\). Their orders are coprime. Thus
\[
 H\oplus U\subset\mathcal A(LL_U),\qquad
 [LL_U:K^0]\le[L:K^0][L_U:K^0]\le D.
\]
Only the product of the degrees needs to approach \(D\). Any overlap
between the fields can only reduce the degree required. Multiplying
the two size bounds cancels the omitted gains and gives
\[
 A_{K^0}(D)\ge e^{-(1+\beta)\varepsilon} C^{\rm ar}_S D^\beta A(y).
\]
With \(L,H\) fixed, \(\log y\sim\log\log D\). Take the lower limit
and then let \(\varepsilon\) tend to zero. This proves the asymptotic
over \(K^0\). Proposition~\ref{prop:strict} gives the same strict
power loss as before for fields missing \(K^0\), since their arithmetic
images lie in their geometric invariants. Hence eventually
\(A_K(D)=A_{K^0}(D/h)\), proving \eqref{eq:ar}.
\end{proof}

\subsection{A maximum at finitely many primes}
We can eliminate the varying fields from \eqref{eq:ar}. Write
\[
 Y_\ell=H^2_{\text{\'et}}(X_{\bar K},\Z_\ell(1))
       \otimes_{\Z_\ell}(\Q_\ell/\Z_\ell),\qquad
 Y=\bigoplus_\ell Y_\ell,\qquad Y_S=\bigoplus_{\ell\in S}Y_\ell .
\]
By \eqref{eq:dual} we have an exact sequence
\(0\to N\otimes(\Q/\Z)\to Y\xrightarrow{\pi}B\to0\).
The criterion we need is
\begin{equation}\label{eq:lift}
                   \mathcal A(L)=\pi(Y^{G_L}).
\end{equation}
Indeed, \(\mathcal A(L)\) is the kernel of the Hochschild--Serre
differential \(d_2^{0,2}:B^{G_L}\to H^2(L,N)\)
by \cite[Proposition~1.3(ii)]{CTS}. The geometric Picard group equals
the torsion-free \(N\), geometric units are constant and the possible
further obstruction vanishes since \(H^3(L,\bar K^\times)=0\).
As \(B\) is divisible by \eqref{eq:dual}, \cite[(11) and Corollary~3.4]{CTS}
identifies this differential up to sign with the composite
\[
 B^{G_L}\longrightarrow H^1(L,N\otimes(\Q/\Z))
               \longrightarrow H^2(L,N)
\]
of the connecting maps for the above sequence and for
\(0\to N\to N\otimes\Q\to N\otimes(\Q/\Z)\to0\).
The second map is an isomorphism by averaging over finite quotients
on the discrete rational module \(N\otimes\Q\). Exactness at
\(B^{G_L}\) gives \eqref{eq:lift}, allowing lifts of larger order.

Let \(\Delta\) be the finite image of \(G_{K^0}\) on \(N\).
The joint image on \(N\) and \(B\) is open in \(\Delta\times P\)
since it is closed, projects onto the open subgroup \(\Gamma^0\)
and \(\Delta\) is finite. Enlarge \(S\) so the joint image is
\[
             \Omega_S\times\prod_{\ell\notin S}P_\ell,\qquad
             \Omega_S\subset\Delta\times\prod_{\ell\in S}P_\ell .
\]
Use this \(S\) in both constant formulas. The action on \(Y_S\)
factors through \(\Omega_S\). Indeed the actions on \(N\) and on the
dual transcendental lattices determine the action on rational
cohomology, hence on the original integral cohomology lattice.
We claim that
\begin{equation}\label{eq:armax}
 C^{\rm ar}_S=\max_{U\subset Y_S\ \mathrm{finite}}
           \frac{|\pi U|}{I_{\Omega_S}(U)^\beta}.
\end{equation}
For each \(U\), its pointwise fixing field over \(K^0\) gives a pair
in \eqref{eq:ar} with \(H=\pi U\) by \eqref{eq:lift}.
Conversely, for any pair in \eqref{eq:ar}, lift generators of \(H_S\)
to fixed elements of \(Y_S\) using \eqref{eq:lift} and primary
decomposition. They generate a finite subgroup \(U\) with \(\pi U=H_S\).
The product description of the joint image gives
\[
 [L:K^0]\ge I_{\Omega_S}(U)
               \prod_{\ell\in\mathcal P(H)} I_{P_\ell}(H_\ell).
\]
Now \eqref{eq:gain} gives the reverse inequality for the suprema.

\begin{proof}[Attainment and rationality in Theorem~\ref{th:descent}]
For the geometric supremum in \eqref{eq:Cs} take \(U\) in the
\(S\)-primary part of \(B\) and use \(\pi=1\). In either problem
the ambient group \(R=\Omega_S\) or \(\Gamma_S\) contains an open
subgroup \(J=\prod_{\ell\in S}J_\ell\) with each \(J_\ell\) a deep
principal congruence subgroup of \(P_\ell\). In \(\Omega_S\) take
the identity on \(N\). The quotient
\[
 \frac{I_R(U)}{I_J(U)}
    =\frac{[R:J]}{[R_{(U)}:R_{(U)}\cap J]}
\]
takes only finitely many values, as the denominator is at most
\([R:J]\). Each \(J_\ell\) acts trivially on the other primary parts,
so for \(J\) the ratio factors into
\[
           \frac{|\pi U_\ell|}{I_{J_\ell}(U_\ell)^\beta}
                  \in \ell^{(1/b)\Z}\qquad(\ell\in S),
\]
since \(J_\ell\) is pro-\(\ell\) and \(b\) is the denominator of \(\beta\).
Fixing \(U_\ell\) fixes its image, so Lemma~\ref{lem:fixed} and
finite index bound each factor above. Whenever the original ratio
is at least one, all factors are therefore bounded away from zero
as well. Each lies in a discrete set in that range. Only finitely
many such ratios occur, and both problems admit the value one.
Both maxima are attained, and their \(b\)-th powers are rational.
The factor \(h^{-\beta}A_*\) cancels in the ratio of the two leading
constants by \eqref{eq:constant} and \eqref{eq:ar}.
\end{proof}
This gives no effective bound on the depths of the maximizing groups.

\subsection{Sharpness on the Fermat quartic}
Let \(X\) be the surface \(\sum_{i=0}^3 x_i^4=0\) over
\(K=\Q(\mu_8)\). Gvirtz and Skorobogatov
\cite[Lemma~3.1, (21)--(24) and p.~24]{GS} give
\(T=\langle8\rangle\oplus\langle8\rangle\) and trivial action on
\(N\). For every finite \(L/K\), represent a fixed element of \(Y_\ell\)
in rational cohomology and subtract its \(N\otimes\Q_\ell\) component.
That component is fixed and its class maps to zero. The remaining
class belongs to \((V\otimes\Q_\ell)/T_\ell\) by primitivity of
\(T_\ell=T\otimes\Z_\ell\). Conversely fixed classes there give fixed
lifts. Since \(T^\vee=\tfrac18 T\), the map to
\((V\otimes\Q_\ell)/T_\ell^\vee\) becomes multiplication by 8 on
\(B[\ell^\infty]\) after identifying the source by division by 8.
Its kernel across the primes is \(B[8]\), fixed pointwise because
\(T^\vee/T\simeq N^\vee/N\) equivariantly by unimodularity.
Thus \eqref{eq:lift} gives
\[
       \mathcal A(L)=8B^{G_L},\qquad
       A_K(D)=M_K(D)/64\quad(D\ge1).
\]
Here \(t=2\) and \(\delta_0=8\), so the lower comparison is sharp.

We can also evaluate both constants. With \(\gamma\) denoting
Euler's constant, they are
\begin{equation}\label{eq:fermat}
 C^{\rm ar}_{X/K}=\frac{\pi e^\gamma}{8}
       \prod_{p\equiv3\bmod 4}(1-p^{-2}),\qquad
 C_{X/K}=64 C^{\rm ar}_{X/K}.
\end{equation}
Indeed, put \(k=\Q(i)\) and \(\OO_\ell=\Z[i]\otimes\Z_\ell\).
Multiplying a coordinate by \(i\) gives the Gaussian action on
\(T\simeq\Z[i]\) in \cite[(22)]{GS}. Hence \(E=k\), \(m=1\)
and \(G_K\) acts by norm-one units, so \(h=1\).
We claim the image is the full product of the norm-one unit groups
of \(\OO_\ell\), subject only to \(u_2\equiv1\bmod 8\).
The latter condition follows from the fixed kernel \(B[8]\).

To see surjectivity, prescribe such units \(u_\ell\) at finitely many
primes including 2. At odd primes write \(u=z/\bar z\) with \(z\)
a local unit. Take \(z=1+u\) unless \(u\equiv-1\bmod\ell\), when
\(z=i(1-u)\) works. In the split case the two coordinates are
reciprocal, so the test applies to both. At 2 take \(z=(1+u)/2\),
which is \(1\bmod4\). By the Chinese remainder theorem approximate
these units arbitrarily closely by one \(a\in\Z[i]\) with
\(a\equiv1\bmod4\). Factor \(a\) into primary Gaussian primes, those
congruent to \(1\bmod(1+i)^3\). There is no residual unit, since \(a\)
is itself primary and only the unit 1 is primary.
For each prime factor \(\varpi\), choose a Frobenius element
over \(k\) in the convention of \cite[Proposition~3.2]{GS}.
It acts by \(\varpi/\bar\varpi\) at all prescribed primes since
\(a\) is a unit there. The product of these elements with multiplicity acts by
\(a/\bar a\) and fixes \(\mu_8\), since \(a\bar a\equiv1\bmod8\).
Inverting the Frobenius convention just inverts all these products
and gives the same subgroup. Density and compactness prove the claim.

At an odd prime, fixing a vector of exact order \(\ell^j\) forces
\(u\equiv1\bmod\ell^j\). A primitive coordinate is a unit in the
inert case, and in the split case one unit coordinate suffices.
Thus the optimal local ratio for \(\beta=2\) is
\((1-1/\ell)^{-2}\) at split primes and 1 at inert primes, by
the full-level orders. At 2 the units in the image are precisely
\[
 u(r)=\frac{1+4ir}{1-4ir},\qquad r\in\Z_2,
\]
as follows by dividing the above \(z\) by its real part.
The difference \(u(r)-u(s)\) is \(8(r-s)\) times a unit.
Thus a unit fixing an element of exact order \(2^j\) fixes all
of level \(j\), at index \(2^{\max(0,j-3)}\). The best ratio is 64,
attained for every \(j\ge3\).
Consequently \eqref{eq:constant} gives \(C_{X/K}\) as 64 times
the limit of the product of split gains up to \(y\) divided by
\(\log y\). The Dedekind zeta residue of \(k\) is \(\pi/4\)
by the class number formula, since \(\Z[i]\) is Euclidean and has
four units.
In the inverse Mertens product \cite[(1) and Theorem~1, (C1)--(C2)]{GL}
remove the ramified factor 2 and the inert factors
\((1-p^{-2})^{-1}\) for \(p^2\le y\). This gives \eqref{eq:fermat}.

\section{A uniform criterion in Picard rank one}

For a family of surfaces the exceptional primes can vary. In Picard
rank one the following two bounds suffice to make the order estimate
uniform. The index here is taken in the full adelic product.

\begin{corollary}\label{cor:uniform}
Suppose \(\operatorname{rk}N=1\), \(E=\Q\),
\(|\disc N|\le B_0\) and \([P:\Gamma^0]\le J_0\). Then for all
\(D\ge1\),
\[
          A_K(D)\asymp_{B_0,J_0} M_K(D)
                   \asymp_{B_0,J_0}D^{1/10}.
\]
\end{corollary}
\begin{proof}
The special orthogonal stabilizers of \(T_\ell\) and its dual agree
by duality. Also \(|\disc T|=|\disc N|\), since the discriminant
groups of both primitive perpendicular lattices identify with
\(H^2(X(\C),\Z(1))/(N\oplus T)\) by restriction. Thus outside a fixed
finite set depending only on \(B_0\), the estimates for \(P_\ell\)
in Section~\ref{sec:good} are uniform, and the product of gains is
bounded by \eqref{eq:orders}.

At each remaining prime there are only finitely many integral isometry
types of \(T_\ell\). Indeed the symmetric integral Gram matrices with
bounded determinant valuation form a compact set. For \(J'\) sufficiently
close to \(J\), the matrix \(J^{-1}J'\) has a \(J\)-self-adjoint integral
square root \(U\) congruent to the identity. Use the binomial series
for \((1+Z)^{1/2}\) with \(Z=J^{-1}J'-1\) in
\(\ell^3\operatorname{Mat}_{21}(\Z_\ell)\). The denominators of the
coefficient of \(Z^i\) divide \(2^i i!\), so this works even at 2.
Then \(U^{\mathsf t}JU=J'\), showing that the isometry classes are open.
Apply Lemma~\ref{lem:fixed} to the resulting finite list. Together with
\(I_P(H)\le J_0 I_{\Gamma^0}(H)\le J_0 I_\Gamma(H)\) this proves the
upper bound.

Choose one fixed prime outside the exceptional set. The image of
\(G_K\) there lies in the full orthogonal group, so fixing all of
\(B[\ell^k]\) costs at most \(2a_\ell\ell^{210k}\) for \(k\ge1\),
and gives \(\ell^{21k}\) classes. The successive upper bounds on
degree have constant ratio \(\ell^{210}\). Taking the largest admissible
level, or the trivial subgroup below the first bound, gives the lower
estimate. Finally \cite[Proposition~5.1]{CTS} bounds the index of the
arithmetic image by \(\delta_0^{21}\le B_0^{21}\).
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.


\begin{thebibliography}{OSZ}
\raggedright

\bibitem[CM]{CM}
A.~Cadoret and B.~Moonen,
\emph{Integral and adelic aspects of the Mumford--Tate conjecture},
\href{https://doi.org/10.1017/S1474748018000233}{J.~Inst. Math. Jussieu
\textbf{19} (2020), 869--890}.

\bibitem[CTS]{CTS}
J.-L.~Colliot-Th\'el\`ene and A.~N.~Skorobogatov,
\emph{Sur le groupe de Brauer transcendant},
\href{https://arxiv.org/abs/1106.6312v2}{arXiv:1106.6312v2} (2011).

\bibitem[De]{De}
P.~Deligne, notes by J.~S.~Milne,
\emph{Hodge cycles on abelian varieties},
in \emph{Hodge Cycles, Motives, and Shimura Varieties},
Lecture Notes in Math. \textbf{900}, Springer, 1982, 9--100.
\href{https://jmilne.org/math/Documents/Deligne82_2003.pdf}{Revised text, 2003}.

\bibitem[DM]{DM}
P.~Deligne and J.~S.~Milne,
\emph{Tannakian categories},
in \emph{Hodge Cycles, Motives, and Shimura Varieties},
Lecture Notes in Math. \textbf{900}, Springer, 1982, 101--228.
\href{https://www.jmilne.org/math/xnotes/tc2018.pdf}{Corrected text, 2018}.

\bibitem[GL]{GL}
S.~R.~Garcia and E.~S.~Lee,
\emph{Unconditional explicit Mertens' theorems for number fields and
Dedekind zeta residue bounds}, \href{https://arxiv.org/abs/2007.10313v4}{arXiv:2007.10313v4} (2021).

\bibitem[GS]{GS}
D.~Gvirtz and A.~N.~Skorobogatov,
\emph{Cohomology and the Brauer groups of diagonal surfaces},
Duke Math. J. \textbf{171} (2022), 1299--1347.
\href{https://arxiv.org/abs/1905.11869v2}{Cited version, arXiv:1905.11869v2}.

\bibitem[LLZ]{LLZ}
S.~Le Fourn, D.~Lombardo and D.~Zywina,
\emph{Torsion bounds for a fixed abelian variety and varying number field},
\href{https://arxiv.org/abs/2208.02345v2}{arXiv:2208.02345v2} (2023).

\bibitem[Mo]{Mo}
S.~Monnet,
\emph{Explicit bounds on the transcendental Brauer group of K3 surfaces
with principal complex multiplication}, \href{https://arxiv.org/abs/2502.08723v1}{arXiv:2502.08723v1} (2025).

\bibitem[OS]{OS}
M.~Orr and A.~N.~Skorobogatov,
\emph{Finiteness theorems for K3 surfaces and abelian varieties of CM type},
Compos. Math. \textbf{154} (2018), 1571--1592, \href{https://arxiv.org/abs/1704.01647v2}{arXiv:1704.01647v2}.

\bibitem[OSZ]{OSZ}
M.~Orr, A.~N.~Skorobogatov and Yu.~G.~Zarhin,
\emph{On uniformity conjectures for abelian varieties and K3 surfaces},
\href{https://arxiv.org/abs/1809.01440v3}{arXiv:1809.01440v3} (2019).

\bibitem[Va]{Va}
D.~Valloni,
\emph{Complex multiplication and Brauer groups of K3 surfaces},
\href{https://arxiv.org/abs/1804.08763v3}{arXiv:1804.08763v3} (2021).

\bibitem[Za]{Za}
Yu.~G.~Zarhin, \emph{Hodge groups of K3 surfaces},
\href{https://doi.org/10.1515/crll.1983.341.193}{J.~Reine Angew. Math.
\textbf{341} (1983), 193--220}.

\end{thebibliography}
\end{document}